\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[margin=25mm,headheight=15pt,headsep=7mm,footskip=12mm]{geometry}
\usepackage{xcolor,fancyhdr}
\definecolor{pine}{HTML}{006453}
\definecolor{ink}{HTML}{122F35}
\usepackage[colorlinks=true,allcolors=pine,pdfencoding=auto,
 pdftitle={A sharp remainder for the Chase-Lovett binary entropy inequality},
 pdfauthor={Shenhao Huang},pdfsubject={Research draft, version 1. AI-assisted, without independent human peer review.},
 pdfkeywords={binary entropy, Chase-Lovett, Boppana, union-closed sets, Lean 4}]{hyperref}
\fancypagestyle{first}{\fancyhead{}}
\newcommand{\parttitle}[2]{\par\noindent{\large\bfseries\color{ink}\textcolor{pine}{#1}\quad #2}\par\medskip}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\noteurl}{https://shenhuang343.github.io/frankl/entropy-remainder.html}
\newcommand{\prfurl}{https://github.com/shenhuang343/frankl/blob/33c3f9a86779084b33ac42a5543cdb409d1313da81182f1f7f78f83fa2894460}
\newcommand{\EE}{\mathbb E}
\newcommand{\ph}{\varphi}
\newcommand{\cs}{c_{\ast}}
\newcommand{\ts}{t_{\ast}}
\newtheorem{lemma}{Lemma}
\newtheorem*{mainthm}{Theorem}
\selectfont
\begin{document}
\thispagestyle{first}
\noindent{\sffamily\bfseries\color{pine} INFORMATION THEORY \enspace / \enspace EXTREMAL SET THEORY}\par\medskip
\noindent{\LARGE\bfseries\color{ink}A sharp remainder for the Chase--Lovett\\[4pt] binary entropy inequality}\par\medskip
\noindent{\large Shenhao Huang}\quad
\href{https://orcid.org/0009-0009-0442-9959}{\small ORCID 0009-0009-0442-9959}
\par\medskip
\noindent\textbf{Abstract.}
We determine the largest coefficient of a specified two-term correction to the
Chase--Lovett inequality for binary entropy. A sum of squares reduces the problem
to the diagonal. There a seventh-derivative argument gives strict supporting lines
for a quotient and singles out a unique interior contact point away from the
golden-ratio zero. Two rational sign tests locate this point in an interval of
width $10^{-18}$ and the coefficient in one of width $10^{-22}$.
The contact argument extends an earlier Lean-verified estimate.
\par\bigskip
\parttitle{1}{The coefficient problem}
In the entropy method for Frankl's union-closed sets conjecture \cite{gilmer},
two independent sets omit a given element with probabilities $x$ and $y$.
Their union omits it with probability $xy$. This leads to a comparison between
$h(xy)$ and the two input entropies \cite{cl,ahs,sawin}. Write
\[
 h(x)=-x\log x-(1-x)\log(1-x),\qquad
 r=\frac{\sqrt5-1}{2},\qquad \ph=1+r=1/r,
\]
with natural logarithms and $0\log 0=0$. Put $C(x)=x(1-x)(x-r)^2$.
Call $c$ admissible if, for every $x,y\in[0,1]$,
\begin{equation}\label{eq:pair}
 h(xy)\ge \frac{\ph}{2}\big[xh(y)+yh(x)\big]
       +\frac c2\big[yC(x)+xC(y)\big]+\frac{xy}{4}(x-y)^2 .
\end{equation}
Only $c$ varies. Removing both corrections gives Corollary 3.2 of \cite{cl}.
On the diagonal the uncorrected bound is Boppana's inequality \cite{bop}.
Ho \cite{ho} varies the exponent in that inequality. Here the exponent stays two.
\begin{mainthm}
Define $F(x)=h(x^2)-\ph xh(x)$, $m(x)=xC(x)$ and $Q=F/m$ on
$D=(0,1)\setminus\{r\}$. There is a unique $\ts\in D$ with $Q'(\ts)=0$.
The largest admissible coefficient is $\cs=Q(\ts)$, and
\begin{align*}
 0.440962734457241551 &< \ts < 0.440962734457241552,\\
 0.8915492851892689028451 &< \cs < 0.8915492851892689028452 .
\end{align*}
For $c=\cs$, equality in \eqref{eq:pair} holds precisely when $xy=0$
or $x=y\in\{r,\ts,1\}$.
\end{mainthm}
\noindent\textbf{Scope.} The archived draft \cite{archive} proves \eqref{eq:pair} at a fixed
coefficient and brackets the optimum to width $10^{-18}$. We use its two
proof ingredients below. The stationary point, finer bracket and equality
cases at the optimum are additional written deductions. They have not been
formalized in Lean. The general union-closed sets conjecture remains open.

\medskip
\noindent\small\textsf{Paper and code}\quad \url{https://shenhuang343.github.io/frankl/entropy-remainder.html}
\newpage\normalsize
\parttitle{2}{A sum of squares reduces the problem to one variable}
The diagonal captures every obstruction to increasing $c$. To see why, keep
the full error in the passage from a pair of inputs to the two diagonal pairs.
Write $w_n=1/((n+1)(n+2))$ and $K(x,y)=xh(y)+yh(x)-h(xy)$.
\begin{lemma}\label{lem:gram}
For $xy>0$ we have
\begin{align}
 h(xy)-\frac{\ph}{2}\big[xh(y)+yh(x)\big]
 &=\frac{y^2 F(x)+x^2 F(y)}{2xy}\notag\\[-2pt]
 &\quad+\frac{xy}{2}\sum_{n\ge0} w_n(x^{n+1}-y^{n+1})^2 .
 \label{eq:gram}
\end{align}
Consequently $c$ is admissible exactly when $F(x)\ge c\,m(x)$ on $[0,1]$.
\end{lemma}
\begin{proof}
Integrate the power series for $-\log(1-u)$ from $0$ to $x$ to get
\[
 J(x)=x+(1-x)\log(1-x)=\sum_{n\ge0}w_n x^{n+2}.
\]
Since $\sum w_n=1$ by telescoping, the series converges uniformly up to
$x=1$. The terms involving $\log x$ and $\log y$ cancel in $K$, giving
\[
 K(x,y)=xy-xJ(y)-yJ(x)+J(xy)
       =\sum_{n\ge0} w_n (x-x^{n+2})(y-y^{n+2}).
\]
In the combination $y^2K(x,x)-2xyK(x,y)+x^2K(y,y)$, each summand is
a square. Expanding the same combination using the definition of $K$ gives
\[
 2xyh(xy)-y^2h(x^2)-x^2h(y^2)
       =(xy)^2\sum_{n\ge0}w_n(x^{n+1}-y^{n+1})^2.
\]
Dividing by $2xy$ gives \eqref{eq:gram}. The term $n=0$ gives precisely
$xy(x-y)^2/4$, and $n=1$ is strictly positive when $x\ne y$. Substituting
$F\ge c\,m$ now gives \eqref{eq:pair}. The case $xy=0$ is immediate.
Conversely, set $y=x$ in \eqref{eq:pair}.
\end{proof}
\noindent\textbf{An averaged form.}
For independent copies $X,Y$ of a finitely supported variable in $[0,1]$,
let $u=\EE X$ and $M_j=\EE X^j$. Taking expectations in \eqref{eq:pair} yields
\[
 \EE h(XY)\ge \ph u\,\EE h(X)+c u\,\EE C(X)
                 +\tfrac12(u M_3-M_2^2).
\]
Indeed, independence gives $\EE[XY(X-Y)^2]=2uM_3-2M_2^2$.
Thus the last term can be positive even when $C(X)=0$ almost surely.
For example, if $X$ takes $r$ and $1$ with equal probabilities, it contributes
$r(1-r)^2/8$. This is a local entropy comparison. It yields no claim here
of a new universal element frequency in union-closed families.

\medskip\noindent
The remaining question is how small $Q(x)$ can be. At $0,r,1$, both $F$
and $m$ vanish. At $r$ this follows from $r^2=1-r$ and $\ph r=1$.
It suffices to minimize $Q$ on $D$, including both sides of $r$.
\newpage\normalsize
\parttitle{3}{A global supporting line at every point of the quotient}
Set $\delta=1-r$. Factoring $1-x^2$ gives
\begin{align*}
 F(x)&=\delta xh(x)-(1-x)\big[(1+x)\log(1+x)+(1-x)\log(1-x)\big],\\
 F'(x)&=\delta\big[h(x)+x\log((1-x)/x)\big]
        +2\big[x\log(1+x)+(1-x)\log(1-x)\big].
\end{align*}
The derivative tends to zero at $0$, giving $F'_+(0)=0$ by the mean value
theorem. At $r$, use $h'(r)=\log r$, $h'(r^2)=-\log r$ and
$h(r)=-(r+2r^2)\log r$ to get $F'(r)=0$.
Differentiating in the interior gives
\begin{align*}
 F^{(7)}(x)&=-\frac{48\delta}{x^5}-\frac{120\delta}{(1-x)^6}
              +\frac{48r}{(1-x)^5}
              +\frac{48}{(1+x)^5}+\frac{240}{(1+x)^6}<0.
\end{align*}
Indeed, $48r(1-x)<120\delta$. The last two terms together are at most
$288/(1+x)^5\le 9/x^5$, and $9<48\delta$.

\begin{lemma}\label{lem:tan}
If $t,x\in D$ and $x\ne t$, then
$Q(x)>Q(t)+Q'(t)(x-t)$.
\end{lemma}
\begin{proof}
Write $L(s)=Q(t)+Q'(t)(s-t)$. If the claim fails, define
\[
 d=\frac{m(x)L(x)-F(x)}{m(x)(x-t)^2}\ge0,
 \qquad U(s)=F(s)-m(s)\big[L(s)-d(s-t)^2\big].
\]
The function $U$ vanishes at the five distinct points $0,t,r,x,1$.
Rolle's theorem gives four zeros of $U'$ strictly between successive
zeros of $U$. Three more occur at $0,r,t$. Indeed, $m$ has double zeros
at $0,r$, and $mL$ matches both the value and the derivative of $F$ at $t$.
The derivative is continuous from the right at zero, so six more applications
of Rolle's theorem give an interior zero of $U^{(7)}$. But $m$ has leading
term $-s^5$, whence $U^{(7)}=F^{(7)}-5040d<0$. This contradiction works
even when $x$ and $t$ lie on opposite sides of $r$.
\end{proof}

\noindent\textbf{Proof of the theorem.}
Let $a,b$ denote the two stated endpoints for $\ts$. The rational certificate
on the next page gives $Q'(a)<0<Q'(b)$, with $0<a<b<r$.
Continuity gives a stationary point $\ts\in(a,b)$. By Lemma~\ref{lem:tan}
the horizontal tangent at any stationary point lies strictly below every
other value on $D$. Thus the point is unique and is the global minimizer.
Lemma~\ref{lem:gram} now identifies $\cs=Q(\ts)$ as the largest admissible
coefficient. The tangent at $b$ gives
\begin{equation}\label{eq:trap}
 Q(b)-(b-a)Q'(b)<Q(\ts)<Q(b).
\end{equation}
For $xy>0$, the $n=1$ square in \eqref{eq:gram} forces $x=y$ at equality.
On the positive diagonal the only zeros of $F-\cs m$ are $r,1$ and $\ts$.
If $xy=0$ both sides vanish. This proves the stated equality classification.
\hfill$\square$
\newpage\normalsize
\linespread{1.025}\selectfont
\parttitle{4}{A rational certificate for the two sign tests}
For reproducibility we give the bounds and the truncation rule. All finite
decimals in this note denote exact rationals. For $u\in(0,1)$ set
$z=(1-u)/(1+u)$ and $S(z)=2\sum_{j=0}^{99} z^{2j+1}/(2j+1)$. Then
\[
 S(z)\le -\log u \le S(z)+2z^{201}/(1-z^2).
\]
This follows by bounding the tail of the series for $2\operatorname{arctanh}z$
by a geometric series. Take $k=\lfloor\sqrt{5\cdot10^{80}}\rfloor$ by integer
square root, so $\sqrt5\in[k,k+1]/10^{40}$. At each $x=a,b$ evaluate the
log bounds at $x,1-x,x^2,1-x^2$. Use rational interval arithmetic in
\begin{align*}
 F'(x)&=2x h'(x^2)-\ph\big[h(x)+xh'(x)\big],\qquad h'(u)=\log((1-u)/u),\\
 m'(x)&=x(2-3x)(x-r)^2+2x^2(1-x)(x-r),\\
 Q(x)&=F(x)/m(x),\qquad Q'(x)=\big[F'(x)-m'(x)Q(x)\big]/m(x).
\end{align*}
Taking the smallest and largest endpoint products for multiplication,
and reciprocating only positive denominator intervals, gives
\[
 -4<10^{18}Q'(a)<-3,\qquad 1<10^{18}Q'(b)<2,
\]
\[
 0.8915492851892689028451<Q(b)-(b-a)Q'(b)<Q(b)<0.8915492851892689028452.
\]
Together with \eqref{eq:trap} this proves the numerical enclosure.

\noindent\textbf{Reproduction and provenance.}
Download \href{https://shenhuang343.github.io/frankl/check_contact.py}{\texttt{check\_contact.py}}
from the \href{\noteurl}{paper page} and run
\texttt{python3 -IBS check\_contact.py} (Python 3.10 or newer).
It checks these rational inequalities only. In the
\href{\prfurl/formal/Frankl/GoldenPair.lean}{archived Lean 4 file},
\texttt{Frankl.Golden.pair\_bound} uses $c=0.891549285189268902$,
\texttt{best\_interval} bounds the supremum to $10^{-18}$, and
\texttt{equality} concerns the original Chase--Lovett inequality.
The archived \href{\prfurl/rows/golden.md}{proof} contains the square expansion and
supporting-line argument for $t<r$. This draft extends that argument.
OpenAI Codex assisted with the mathematics, writing and code, including
the contact-point deduction. The DOI in \cite{archive} identifies the earlier archive.
\begingroup
\small
\setlength{\parskip}{0pt}
\renewcommand{\refname}
\endgroup

{\large References}
\begin{thebibliography}{9}
\setlength{\itemsep}{2pt}
\bibitem{ahs} R. Alweiss, B. Huang and M. Sellke.
Improved lower bound for Frankl's union-closed sets conjecture. \arx{2211.11731v4}, 2024.
\bibitem{bop} R. B. Boppana.
A useful inequality for the binary entropy function. \arx{2301.09664}, 2023.
\bibitem{cl} Z. Chase and S. Lovett.
Approximate union closed conjecture. \arx{2211.11689}, 2022.
\bibitem{gilmer} J. Gilmer.
A constant lower bound for the union-closed sets conjecture. \arx{2211.09055}, 2022.
\bibitem{ho} B. S. Ho. A generalization of Boppana's entropy inequality. \arx{2601.19327}, 2026.
\bibitem{archive} S. Huang with Codex. Partial results on Frankl's union-closed sets conjecture.
Zenodo, snapshot-2026-12-28. \href{https://doi.org/10.5281/zenodo.25703331}{doi:10.5281/zenodo.25703331}.
\bibitem{sawin} W. Sawin. An improved lower bound for the union-closed sets conjecture. \arx{2211.11504v3}, 2023.
\end{thebibliography}
\end{document}